\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Which translations preserve normality on compact groups?},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\N}{\mathbb N}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\cP}{\mathcal P}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cF}{\mathcal F}
\newcommand{\cL}{\mathcal L}

\newcommand{\ov}[1]{\overline{#1}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ra}{\longrightarrow}
\newcommand{\HH}{\mathsf H}

\newcommand{\PU}{\mathrm{PU}}

\begin{document}
\begin{center}
{\LARGE\bfseries Which translations preserve normality\\[3pt]
on compact groups?\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
Let $T$ be a continuous surjective endomorphism of a compact
metrizable group, ergodic for Haar measure. A point is normal
if its orbit is equidistributed for Haar measure. We prove that
left or right translation by $y$ preserves normality exactly when
every empirical limit of $y$ has zero entropy. This extends
Rauzy's theorem and answers questions of Downarowicz and Weiss
and of Bergelson and Downarowicz. The result holds for arbitrary
F{\o}lner sequences and for asymptotically invariant probability
weights, with no bound on the entropy. For conjugation one must
test the image of $y$ modulo the centre.

The proof constructs a joining whose image under multiplication
differs from Haar measure. We couple two sequences of independent
fair signs and compute the first derivative of a prescribed matrix
coefficient. A lifting theorem for weak specification realizes
the joining along the entire sequence on which the parameter
has the prescribed law. Given a parameter orbit and countably many sequences of
weights, we construct one normal point that detects failure of
determinism for every continuous translation rule on that
orbit's space. The rule may be chosen after the point. On a finite group shift we determine the
exact range, at fixed entropy, of the optimal frequency of
the identity after translation. This gives the possible best
agreement frequencies with the Liouville function. Every value
in the range occurs for an ergodic law.
\end{abstract}

\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.35em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\clearpage
\section{Translating a normal point}\label{sec:intro}

A real number $x$ is normal in base $q\ge2$ if the orbit
$(q^nx\bmod 1)_{n\ge0}$ is uniformly distributed. Which $y$ can
one add to \emph{every} such $x$ without losing normality?
Rauzy's theorem \cite{Rauzy}, in the entropy formulation
of \cite[Theorem~4.6]{BD}, says that these are precisely the $y$
for which every empirical limit under multiplication by $q$ has
entropy zero. The condition involves the dynamics of $y$ alone. It makes
sense on any compact group equipped with an endomorphism.

For a first example, use coordinatewise multiplication on the
space of one-sided sign sequences and take the left shift. Suppose
that $y$ is generic for independent signs with probability $p$
of $+1$, where $0<p\le1/2$. Couple a fair sign $X$ with a sign
$Y$ of this law by requiring $X=+1$ whenever $Y=+1$. Then
\[
                  \Prb(XY=+1)=\tfrac12+p.
\]
Independent repetitions give a stationary joining. If we can
realize that joining above the \emph{given} sequence $y$, we
obtain a normal $x$ for which $xy$ fails even the test of single
letters. In this example the coupling is optimal for agreement,
since the excess mass $1/2-p$ of negative signs must be accounted
for. Two issues arise for a general group. Dependence between
successive times limits the available couplings. And dependence
between the two processes need not be visible in their product.

\subsection{The criterion}

All topological systems below have compact metrizable spaces and
continuous maps. We use natural logarithms. Let $w=(w_m)_{m\ge1}$
be a sequence of probabilities on $\N_0=\{0,1,\ldots\}$ with
\begin{equation}\label{eq:reiter}
 \delta(w_m):=\sum_{n\ge0}|w_m(n)-w_m(n-1)|\ra0,
 \qquad w_m(-1)=0.
\end{equation}
We call $w$ a Reiter sequence. Examples are uniform weights on an
arbitrary F{\o}lner sequence of finite sets and normalized weights
$1/n$ on $U_m<n\le V_m$ with $U_m\ge1$ and $V_m/U_m\to\infty$.

For $(Z,S)$ write
\[
 e_m^w(z)=\sum_{n\ge0}w_m(n)\delta_{S^nz},\qquad
 V_w(z)=\{\text{weak limits of subsequences of }e_m^w(z)\}.
\]
Limits are invariant by \eqref{eq:reiter}. A point is
\emph{$w$-generic} for $\nu$ if $e_m^w(z)\to\nu$ and
\emph{$w$-deterministic} if every $\nu\in V_w(z)$ has
measure-theoretic entropy zero. For a sequence in a compact
alphabet these terms refer to the one-sided shift.

Let $G$ be a compact metrizable group with Haar probability
$\lambda$. Throughout, $T:G\to G$ is a continuous surjective
endomorphism ergodic for $\lambda$. Let $N_w$ denote the
$w$-generic points for $\lambda$, called normal points, and
$D_w$ the $w$-deterministic points.

\begin{thm}\label{th:main}
For every $G,T,w$ as above,
\begin{equation}\label{eq:main}
             \{y:yN_w\subset N_w\}
                =D_w=\{y:N_w y\subset N_w\}.
\end{equation}
More generally, for $b,c\in G$, let $L_n$ be the transformation
$x\mapsto (T^nb)x(T^nc)$. Then
\[
              bN_wc\subset N_w
              \quad\Longleftrightarrow\quad
              (L_n)_{n\ge0}\ \text{is $w$-deterministic}.
\]
If the empirical measures of $(L_n)$ converge to a positive
entropy law along a prescribed subsequence of $w$, some $x\in N_w$
has $bxc$ generic along that very subsequence for a law different
from $\lambda$.
\end{thm}

Give the set $\cL$ of maps $x\mapsto bxc$ the topology of
uniform convergence. It is a compact continuous image of $G^2$.
Pairs $(b,c)$ and $(b',c')$ give the same map precisely when
$(b',c')=(bz,z^{-1}c)$ for some $z$ in the centre $Z(G)$.
Surjectivity gives $T(Z(G))\subset Z(G)$. Thus $T\times T$
induces a continuous map on $\cL$. In particular, for
conjugation the effective parameter is the orbit on the
quotient by the centre.

\begin{cor}\label{cor:conj}
Conjugation by $b$ preserves normality if and only if
$bZ(G)$ is $w$-deterministic for the induced map on $G/Z(G)$.
\end{cor}

Indeed the conjugations form a copy of $G/Z(G)$ in $\cL$, and
passing from a point to its forward orbit in sequence space is
a topological conjugacy onto the image, with inverse evaluation at
zero. The same observation gives \eqref{eq:main} from the
bilateral statement. Also $D_w$ is a subgroup. A joint limit
for two deterministic points has entropy at most the sum of its
two marginal entropies, and multiplication and inversion give
factors. As the identity lies in $D_w$, its left and right
preservers both equal $D_w$.

\subsection{Which point may be chosen first?}

We also allow a sequence of translations unrelated to the
endomorphism. We then test equidistribution of a sequence of group
elements, meaning convergence of its weighted empirical
distribution to $\lambda$. In general these elements are not
successive iterates of one point.

\begin{thm}\label{th:common}
Fix $(Z,S)$, a point $z\in Z$ and a countable family of
Reiter sequences. There exists $x\in G$, normal for every
sequence in this family, such that for every continuous
$A:Z\to\cL$ and every $w$ in the family,
\begin{equation}\label{eq:common}
 \big(A(S^nz)(T^nx)\big)_{n\ge0}
  \ \text{is $w$-equidistributed}
  \quad\Longleftrightarrow\quad
 \big(A(S^nz)\big)_{n\ge0}\ \text{is $w$-deterministic}.
\end{equation}
When the right side holds, equidistribution holds for all $x\in N_w$.
\end{thm}

For instance, take a list of points $y_i$ of $G$, use the
coordinatewise action on $G^{\N}$ and take $z=(y_i)_i$.
One normal point detects every failure of determinism on this
list, on both sides and for each of the prescribed sequences
of weights. The subsequences displaying the failures may differ.
Theorem~\ref{th:main} allows a prescribed subsequence for a
single test. We will give the arbitrary-translation version of
this last assertion as well.

\subsection{Previous results and plan of proof}

For ordinary averages on compact abelian groups of finite
entropy, \eqref{eq:main} answers Question~1.4 of Downarowicz
and Weiss \cite{DW}. For F{\o}lner sequences it answers
Questions~6.7 and 6.15 of Bergelson and Downarowicz \cite{BD}.
The latter authors prove the inclusion from determinism to
preservation in finite entropy, identify the preservers of
determinism, and establish necessity for several classes of
abelian systems, including ergodic toral endomorphisms
\cite[Corollary~6.9, Remark~6.10 and Sections~6.3--6.5]{BD}.
See also Kamae \cite{Ka76} and the discussion in
\cite[footnote~10]{BD}. The question here keeps the
endomorphism fixed. Simultaneous normality in all integer
bases is treated by Manai \cite{Manai}.

The measure-theoretic task already has a restriction in the
abelian case. For some \emph{one} nontrivial character $\chi$
and some joining $\theta$ of Haar measure and a positive entropy
law of the parameter, one needs
\begin{equation}\label{eq:diagonal}
                   \int\chi(x)\chi(y)\dd\theta\ne0 .
\end{equation}
An arbitrary nonproduct joining might detect two different
characters. Section~\ref{sec:signs} gives a way to prescribe
the test. The translates of a nontrivial character are
orthogonal under Haar measure. We use this fact to choose two
martingale differences. Each gives a sequence of independent
fair signs after randomization. If the signs at corresponding
times are coupled with correlation $t$, the derivative of the
left side of \eqref{eq:diagonal} at zero can be made nonzero.
For a noncommutative group, the derivative must survive a sum
over matrix indices. Orthogonality across the indices and the
times gives both conclusions at once.

Section~\ref{sec:matrices} applies this calculation and deduces
the theorems from two lifting results. Section~\ref{sec:groups}
justifies the dynamical properties of the group. We use
Dateyama's theorem \cite{Da} on the abelian part and the
structure theory of Kitchens and Schmidt \cite{KS}.
Sections~\ref{sec:lift} and~\ref{sec:sim} prove the lifting
results. The first retains every index of a given sequence of
convergent averages. The second realizes all possible joint
limits while keeping the Haar marginal fixed.

Finally Section~\ref{sec:agreement} returns to the first
example. Given a stationary law of entropy $h$ on signs, how
often can a sequence generic for it agree with a fixed normal
sequence? At fixed $0<h<\log 2$, as the law varies, the
optimal agreement frequencies form the interval
\[
         \left[\tfrac12+b^{-1}(h),\
                        1-b^{-1}(\log2-h)\right),
\]
where $b$ is binary entropy and the inverse takes values in
$[0,1/2]$. The independent biased example attains the lower
endpoint. The upper endpoint can only be approached. We give
the finite-alphabet version in Theorem~\ref{th:range} and
apply it to two arithmetic sequences in
Corollary~\ref{cor:liouville}.

\section{Producing a correlation in a prescribed sum}\label{sec:signs}

In this section $(X,\mu,R)$ and $(Y,\nu,S)$ are invertible
measure-preserving systems on standard probability spaces. A
joining is an invariant probability on the product with the
indicated marginals. We write $J(\mu,\nu)$ for the set of
joinings and $\cP_\nu$ for the Pinsker $\sigma$-field, the largest
invariant $\sigma$-field of entropy zero, with the measure
understood. All $\sigma$-fields are completed. The second
system need not be ergodic.

\begin{thm}\label{th:detect}
Suppose $\cP_\mu$ is trivial. Let $f_1,\ldots,f_d\in L^2(\mu)$
satisfy
\begin{equation}\label{eq:orth}
 \{f_j\circ R^n:1\le j\le d,\ n\in\Z\}
       \quad\text{is an orthonormal family indexed by $(j,n)$.}
\end{equation}
For $g_1,\ldots,g_d\in L^2(\nu)$ the following are equivalent.
\begin{enumerate}
\item For every $\theta\in J(\mu,\nu)$,
$\int\sum_{j=1}^d f_j(x)g_j(y)\dd\theta=0$.
\item Every $g_j$ is $\cP_\nu$-measurable.
\end{enumerate}
\end{thm}

The pairing in the theorem is bilinear, also for complex
functions. Each $f_j$ has mean zero by Bessel's inequality
applied to the constant function. To prove the nonvanishing
assertion we first describe the sign sequences available to us.

Kanigowski, Ku\l aga-Przymus, Lema\'nczyk and de la Rue
\cite[Lemma~6.4 and Section~6.2]{KKLR} couple a finite-valued
stationary process of positive entropy to a prescribed nontrivial
finite real Bernoulli process with nonzero covariance. They
randomize conditional distributions given the past. Here we
need the prescribed pairing of the two families, including
their indices. We randomize on both sides, using the future
as the conditioning direction, and make the first-order term
of this pairing nonzero.

\subsection{Martingale differences from finite partitions}

For a finite measurable partition $\alpha$ of $Y$, set
$\cF_n=\bigvee_{k\ge n} S^{-k}\alpha$. We will use real functions
$v$ with
\begin{equation}\label{eq:md}
        |v|\le1,\qquad v\in L^\infty(\cF_0),\qquad
        \E(v\mid\cF_1)=0 .
\end{equation}
The partition may vary. In particular every time translate of
such a function is allowed, using a translated partition.
Write $\mathcal D_\nu$ for this collection.

\begin{lem}\label{lem:md}
The closed complex span of $\mathcal D_\nu$ is
$L^2(\cP_\nu)^\perp$. In any joining, a function in
$\mathcal D_\nu$ has zero integral against any square-integrable
function of the other system's Pinsker $\sigma$-field.
\end{lem}

\begin{proof}
Work first in the original system or in a joining. Let $\beta$
be a zero entropy finite partition there, and denote by
$\cB_+$ its strict future. We use the same notation for a
partition and its pullback. Since $\HH(\beta\mid\cB_+)=0$,
$\beta$ is measurable in $\cB_+$. The conditional entropy
formula and subadditivity give
\[
 \HH(\alpha\mid\cF_1\vee\cB_+)
    =h(\alpha\vee\beta)=h(\alpha)=\HH(\alpha\mid\cF_1).
\]
Here $\HH$ is Shannon entropy and $h$ denotes entropy rate.
By strict concavity the conditional distribution of $\alpha$
is unchanged when $\cB_+$ is added. Consequently a function as
in \eqref{eq:md} still has conditional mean zero given
$\cF_1\vee\cB_+$. Taking binary $\beta$ proves both
orthogonality assertions.

For the span, the tail $\bigcap_n\cF_n$ lies in $\cP_\nu$.
Indeed, if $\beta$ is a finite partition in the tail, its entire
orbit lies in the factor generated by $\alpha$, so
$h(\alpha\vee\beta)=h(\alpha)$. Write $\alpha^N$ for the
block on $[0,N)$ and similarly for $\beta$. The block $\beta^N$
is measurable in $\cF_N$. Thus
\[
 \HH(\alpha^N\vee\beta^N)
   \ge\HH(\beta^N)+\HH(\alpha^N\mid\cF_N)
   =\HH(\beta^N)+Nh(\alpha).
\]
Division by $N$ shows $h(\beta)=0$. Now take a real simple
function $a$ and choose $\alpha$ reading it. The differences
$\E(a\mid\cF_n)-\E(a\mid\cF_{n+1})$, $n\ge0$, are multiples
of members of $\mathcal D_\nu$. By reverse martingale convergence
their sum in $L^2$ is $a$ minus its projection onto the tail.
Density of simple functions gives the claim.
\end{proof}

In particular if $\cP_\mu$ is trivial, the first coordinate is
independent of $\cP_\nu$ in every joining. This proves the
implication from (2) to (1) in Theorem~\ref{th:detect}.
Using finite partitions in the lemma avoids a finite entropy
assumption on either system.

\subsection{The derivative at independence}

For $v\in\mathcal D_\nu$, conditionally on $y$ draw independent
signs $(B_n)_{n\in\Z}$ with
\[
                  \E(B_n\mid y)=v(S^ny).
\]
The resulting law of $(y,B)$ is invariant. The marginal of $B$
is the fair product law. Indeed, for any nonempty finite
$E\subset\Z$,
\[
             \E\prod_{n\in E} B_n
               =\int\prod_{n\in E}v(S^ny)\dd\nu(y)=0
\]
by conditioning on the strict future of $\min E$.
These moments determine all the finite distributions. In
particular for $g\in L^2(\nu)$ the coefficients
$\int g\,v\circ S^n\dd\nu$ are square summable, by projection
onto the orthonormal functions $B_n$.

\begin{proof}[Proof of the remaining implication in Theorem~\ref{th:detect}]
Suppose some $g_j$ is outside $L^2(\cP_\nu)$. By
Lemma~\ref{lem:md} we can choose $v\in\mathcal D_\nu$ such that
the array
\[
              c_{jn}=\int g_j\,v\circ S^n\dd\nu
\]
is nonzero. By \eqref{eq:orth} and the square summability just
proved, the series
\begin{equation}\label{eq:sum}
             H=\sum_{j,n}c_{jn}\, f_j\circ R^{-n}
\end{equation}
converges in $L^2(\mu)$ to a nonzero function of mean zero.
A second application of Lemma~\ref{lem:md} gives
$u\in\mathcal D_\mu$ with $\int Hu\dd\mu\ne0$.

Use $u$ to obtain signs $A_n$ coupled with $x$ in just the way
that $B_n$ were coupled with $y$. For $-1\le t\le1$ put the
two sign sequences together using independent pairs over time,
each with law
\[
          \Prb(A_n=a,B_n=b)=\tfrac14(1+tab),\qquad a,b\in\{-1,1\}.
\]
Given $A,B$, draw $x$ and $y$ independently using their
respective conditional laws given $A$ and given $B$. The
marginals agree with the two original couplings with signs.
The law $\theta_t$ of $(x,y)$ is invariant, since the
conditional kernels are equivariant almost surely by uniqueness
of disintegration.

For a finite $E\subset\Z$ set $A_E=\prod_{n\in E}A_n$ and
define $B_E$ similarly. The identity
$\E(A_E B_L)=\ind_{E=L}t^{|E|}$, with value one for two empty
sets, gives
\[
   \int f_jg_j\dd\theta_t
        =\sum_{E\subset\Z\,\mathrm{finite}}
                t^{|E|}\E(f_j A_E)\E(g_j B_E).
\]
Indeed expand $\E(f_j\mid A)$ and $\E(g_j\mid B)$ in the Walsh
bases. The expansions converge in $L^2$ and the displayed sum
is absolutely convergent by Cauchy--Schwarz. The empty term
vanishes. The singleton terms yield
\begin{align*}
 \int\sum_j f_jg_j\dd\theta_t
     &= t\sum_{j,n} c_{jn}\int f_j\,u\circ R^n\dd\mu + E_t\\
     &= t\int Hu\dd\mu + E_t,\qquad
       |E_t|\le t^2\sum_j\norm{f_j}_2\norm{g_j}_2 .
\end{align*}
The second equality follows by invariance and \eqref{eq:sum}.
For all sufficiently small nonzero $t$ the integral is nonzero.
\end{proof}

Formula~\eqref{eq:sum} is the reason for requiring orthogonality
across the full set of indices. The individual coefficients
$c_{jn}$ may have arbitrary phases. Their squared moduli add in
the norm of $H$, so that cancellations among them cannot destroy
the test before $u$ is chosen.

\section{Seeing the translation in a joining}\label{sec:matrices}

\subsection{Haar coefficients}

We state two properties used here. Their proofs are in
Section~\ref{sec:groups}. A system $(X,R)$ has \emph{weak
specification} if for every $\eps>0$ there is an integer-valued
$M_\eps(n)=o(n)$ with the following property. Given finitely
many ordered disjoint intervals $[a_i,b_i)$ of
nonnegative integers and points $x_i\in X$, suppose
\[
                a_i-b_{i-1}\ge M_\eps(b_i-a_i)\qquad(i\ge2).
\]
Some $x$ satisfies $d(R^{a_i+r}x,R^rx_i)\le\eps$ throughout
each interval, $0\le r<b_i-a_i$. We use this property for
surjective maps.

\begin{prop}\label{prop:haar}
The system $(G,T)$ has weak specification. Its natural
extension with Haar measure has trivial Pinsker $\sigma$-field.
\end{prop}

Recall that the natural extension of a measure-preserving map
keeps a full trajectory at times in $\Z$ and acts by the
invertible left shift. The invariant law is determined by the
law at time zero, since a finite block is determined by its
earliest state. A joining of two systems lifts to a joining of
the natural extensions by this same construction, and every such
joining projects to a joining of the original systems.
For a measurable observation in a compact metrizable space,
membership in the Pinsker $\sigma$-field on the extension is
equivalent to zero entropy of its stationary process. Indeed,
the two-sided process is the natural extension of the one-sided
process, which has the same entropy. One can also see this by
taking finite quantizations of the observation and their entropy
rates.

\begin{prop}\label{prop:translate}
Let $(Z,\nu,S)$ be a measure-preserving system on a standard probability space and
$A:Z\to\cL$ measurable. The following are equivalent.
\begin{enumerate}
\item Under every joining of $\nu$ and $\lambda$, $A(z)(x)$
has law $\lambda$.
\item The process $(A(S^nz))_{n\ge0}$ has entropy zero under
$\nu$.
\end{enumerate}
\end{prop}

\begin{proof}
Use natural extensions, reading the functions at time zero.
The implication from (2) to (1) follows from
Proposition~\ref{prop:haar} and Lemma~\ref{lem:md}. The
variable $A$ is independent of the Haar coordinate, and
each fixed translation in $\cL$ preserves Haar measure.

For the converse let $\pi$ be a nontrivial irreducible unitary
representation of $G$, of dimension $d$. For $n\ge0$ the
representations $\pi\circ T^n$ are irreducible by surjectivity.
Their equivalence classes are distinct. Indeed, a repetition
would give a periodic class by surjectivity. Summing the
irreducible characters over that cycle would give an invariant
nonzero function of mean zero, by Schur orthogonality.
Consequently
\[
            \sqrt d\,\pi_{kl}(x_n),
       \qquad 1\le k,l\le d,\quad n\in\Z
\]
are orthonormal on the natural extension. To compare negative
times, shift both times forward by the same amount.

For $L(x)=bxc$ put
\[
             a^\pi_{ij,kl}(L)=\pi_{ik}(b)\pi_{lj}(c).
\]
These are well-defined continuous functions of $L$ since a
central element acts by a scalar and its inverse cancels that
scalar. Equivalently, the functions are determined by
\begin{equation}\label{eq:matrix}
         \pi_{ij}(L(x))
               = \sum_{k,l} a^\pi_{ij,kl}(L)\,\pi_{kl}(x).
\end{equation}
By (1) every joining gives integral zero to the left side
with $L=A(z)$. Theorem~\ref{th:detect} with the $d^2$
orthogonal coordinates therefore makes each
$a^\pi_{ij,kl}(A(z))$ measurable in the Pinsker $\sigma$-field.
The collection of coefficients over irreducibles is countable
upon choosing representatives, by separability. It separates
$\cL$, since \eqref{eq:matrix} recovers all matrix entries at
every $x$ and Peter--Weyl separates points of $G$. A continuous
injection of a compact space into this countable product is
a homeomorphism onto its image. Thus $A$ itself is Pinsker
measurable, as required.
\end{proof}

\subsection{Two ways to lift joinings}

We give the exact forms needed in the proof. The notation
$e_m^w(z,x)$ and $V_w(z,x)$ uses the product transformation.
The system $(X,R)$ in the next statements is surjective with
weak specification, and $\mu$ is an invariant probability on it.

\begin{thm}\label{th:lift}
If $z\in Z$ is $w$-generic for $\nu$ and
$\gamma\in J(\nu,\mu)$, there is $x\in X$ with
\[
                         e_m^w(z,x)\ra\gamma.
\]
If $\mu$ is ergodic, one can further require $x$ to be generic
for $\mu$ along any countable family of additional Reiter
sequences fixed in advance.
\end{thm}

\begin{thm}\label{th:sim}
Suppose $\mu$ is ergodic. Given countably many systems
$(Z_l,S_l)$, points $z_l\in Z_l$ and Reiter sequences $w^l$,
there exists $x\in X$ such that simultaneously for every $l$,
\begin{equation}\label{eq:sim}
              V_{w^l}(z_l,x)
                =\bigcup_{\nu\in V_{w^l}(z_l)} J(\nu,\mu).
\end{equation}
In particular $x$ is generic for $\mu$ along every $w^l$.
\end{thm}

Kamae's symbolic lifting result \cite{Ka73}, in the form
given by Downarowicz and Weiss \cite[Theorem~1.2]{DW}, retains
a prescribed subsequence of ordinary averages in full shifts.
See also Conze, Downarowicz and Serafin
\cite[Theorem~2.10 and Lemma~4.1]{CDS} on lifting and
correlations. For Kamae's later result with vague specification
\cite{Ka76} see the account in \cite[Introduction]{D}. Weak
specification implies vague specification
\cite[Corollary~7.7]{CT}. For weak specification, Downarowicz and Weiss
\cite[Theorem~1.3]{DW} obtain a generic point in the prescribed
space, with the pair quasi-generic. Downarowicz
\cite[Theorem~1.4]{D} proves this for arbitrary F{\o}lner
sequences. In these last two results the marginal on $X$ is
ergodic. See \cite[Theorem~6.13]{BD} for the formulation
for algebraic systems. Sections~\ref{sec:lift} and~\ref{sec:sim}
will prove Theorems~\ref{th:lift} and~\ref{th:sim}. We
use the shadowing lemma of \cite{D} after a construction by
sampling short pieces within longer windows. With compatible
conditional laws one can prescribe several limits on the
original sequences simultaneously
(Corollary~\ref{cor:many}).

\subsection{From a law to a failure of equidistribution}

We prove the two introductory theorems using the propositions
and lifting statements above. Fix $A:Z\to\cL$ continuous and
write
$\Psi(z)=(A(S^nz))_{n\ge0}$. This defines a continuous map
from $Z$ to $\cL^{\N_0}$. It intertwines $S$ and the
one-sided shift. Thus
\[
             V_w(\Psi(z))
                   = \{\Psi_*\nu:\nu\in V_w(z)\}
\]
by compactness. Any joint empirical limit for $z$ and a normal
$x$ belongs to $J(\nu,\lambda)$ for some such $\nu$. All
projections of these limits by $(z',x')\mapsto A(z')(x')$
are Haar if $\Psi(z)$ is deterministic, by
Proposition~\ref{prop:translate}. This proves sufficiency
for every normal $x$.

Now prescribe a subsequence $w'$ along which the sequence of
translations is generic for a law of positive entropy. Apply
Proposition~\ref{prop:translate} in $\cL^{\N_0}$ itself, with
the coordinate-zero observer. It gives a joining whose image
under evaluation is a law $\eta\ne\lambda$. Apply
Theorem~\ref{th:lift} above the point $\Psi(z)$ with $w'$ as
the main sequence and $w$ as an additional sequence. We obtain
$x\in N_w$ with
\[
               \sum_{n\ge0}w'_m(n)\delta_{A(S^nz)(T^nx)}
                           \ra \eta .
\]
This also works for an arbitrary sequence of translations by
taking that sequence as the point. For $L_n$ in
Theorem~\ref{th:main}, $L_n(T^nx)=T^n(bxc)$, proving that
theorem. Working with the translation sequence itself here
matters, since convergence of its empirical law need not entail
convergence of the empirical law of $z$.

Finally apply Theorem~\ref{th:sim} with $X=G$, $\mu=\lambda$
and the same $z$ for all the prescribed sequences, obtaining a
single $x$. For any continuous $A$ and any $w$ in the list,
failure of determinism gives $\nu\in V_w(z)$ with
$h(\Psi_*\nu)>0$. Proposition~\ref{prop:translate} now applied
on $Z$ gives a joining in $J(\nu,\lambda)$ with a non-Haar
image. By \eqref{eq:sim} that very joining occurs along a
subsequence for $z,x$. This proves Theorem~\ref{th:common}.

\section{Weak specification and the Haar measure}\label{sec:groups}

The distinction between the abelian and general cases matters
for the topological input. Dateyama \cite[Corollary, p.~345]{Da}
proves weak specification for ergodic automorphisms of compact
metrizable \emph{abelian} groups, under the name \emph{almost
weak specification}. We give the reduction for a general compact
group. We follow the structure theory of Kitchens and Schmidt
\cite{KS}, particularly Proposition~5.7, Corollaries~5.8
and~5.10, and the proof of Lemma~10.1 there. We include the
short argument for the required connecting words. At the end we deduce the Haar assertion
of Proposition~\ref{prop:haar} directly from specification.

\subsection{Reductions and connecting words}

Weak specification passes to surjective topological factors
by uniform continuity, and to finite products by taking the
maximum of finitely many gap functions. It also passes to
inverse limits with surjective bonding maps. For a given
accuracy, closeness at a sufficiently fine stage implies the
required closeness in the limit by compactness. One shadows
at that stage and lifts the resulting point. We can therefore
work with an automorphism $U$ of a compact metrizable group
$K$, by passing to the natural extension. This is a compact
group under coordinatewise multiplication, with the shift as
automorphism. Its Haar measure projects to Haar and is the
natural extension of $\lambda$, hence is ergodic.

An ergodic group automorphism is mixing for Haar measure.
Indeed all nontrivial irreducible classes have infinite orbits
as in the proof of Proposition~\ref{prop:translate}. Given
two nontrivial matrix coefficients, their inner product with
one shifted by $n$ is zero except possibly at one time, by
Schur orthogonality. Apply density. We will also use the converse
criterion that absence of finite nontrivial orbits implies
ergodicity by this same calculation.

The system $(K,U)$ is an inverse limit of closed shift-invariant
subgroups of $L^\Z$ with $L$ a compact Lie group. Take a
countable family of finite-dimensional unitary representations
separating points and let $q$ run through successive finite
products of them. Use the images of the maps
$x\mapsto(q(U^n x))_{n\in\Z}$, taking the alphabet to be
$L=q(K)$. Each is a compact group factor with its Haar measure.
This is the one-dimensional setting of \cite[Section~3]{KS}.

\begin{lem}\label{lem:word}
An ergodic group automorphism has weak specification if its
group is profinite, or if every compact Lie group image of the
group is connected and semisimple.
\end{lem}

\begin{proof}
Consider one of the shift factors. It is of finite type. To
see this, let $K_r$ consist of all symbols that can follow
$r$ copies of the identity. These closed subgroups of $L$
decrease and hence stabilize, first in dimension, then in
number of components. For any occurring word of length at
least the stabilization index $r$, the possible successors
form a coset of $K_r$. They constitute a nonempty subset of
the coset for its suffix of length $r$, so the two cosets
are equal. Induction now shows that words of length at least
$r+1$ occur as soon as all their $(r+1)$-subwords occur.
Compactness gives the corresponding test for whole sequences.
We may take $r\ge1$.

Recoding by occurring $r$-blocks gives a nearest-neighbour
constraint $H\subset L_0\times L_0$, a closed subgroup of the
square of the new alphabet $L_0$. Both projections are onto.
The alphabet is a Lie group image of the original group and
thus either finite or connected semisimple under our hypotheses.
Here a profinite group has only finite Lie group images.

Let $F_n$ be the set of ends of paths of $n$ steps in $H$
starting at the identity. These are closed normal subgroups
of $L_0$. For normality, conjugate the whole path by one with
arbitrarily chosen endpoint. They increase with $n$ and stabilize
at a subgroup $F$, since a compact connected semisimple Lie
group has only finitely many closed normal subgroups. Indeed
the Lie algebra of a connected normal subgroup is a sum of
simple ideals. After quotienting by that connected subgroup,
a remaining discrete normal subgroup lies in the finite centre.

There is an induced continuous surjective endomorphism on
$L_0/F$ taking $aF$ to $bF$ for $(a,b)\in H$. For well-definedness
use stabilization, which forces $b\in F$ whenever $a\in F$.
Continuity follows from the compact graph. Evaluation at zero
modulo $F$ makes this a factor, so it is ergodic. In the finite
case the fixed identity forces a trivial quotient. In the
connected semisimple case the differential of a surjective
endomorphism is an automorphism and preserves the negative
Killing form. The map is a local isometry for the resulting
bi-invariant metric. Its covering degree is one by volume
comparison. Distance from the identity is therefore invariant,
again forcing a trivial quotient.

It follows that at every sufficiently large length any two
symbols can be connected. Start at the first symbol with an
arbitrary path of the given length, then multiply by a path
from the identity correcting the endpoint. To shadow orbit
segments, first enlarge each word at both ends by a bounded
number of letters depending on the accuracy, then connect
the enlarged words. This gives a bounded gap requirement in
the shift factor and proves the lemma by inverse limits.
\end{proof}

\subsection{The connected component}

We first treat a compact connected metrizable group $W$
with an ergodic automorphism $U$. Write $C=Z(W)^0$ and $D=\ov{[W,W]}$. We recall the structure
facts used below. One has $W=CD$, the intersection $C\cap D$
is profinite, and $D$ is connected and topologically perfect,
meaning $\ov{[D,D]}=D$. In a compact connected Lie group its
connected centre and its semisimple derived group give just
this decomposition with finite intersection. Under a
surjection of compact connected Lie groups both subgroups map
onto their counterparts. For the centre this follows by
decomposing the Lie algebra into the centre and the simple
ideals. Passing to inverse limits gives the assertions for $W$.
More explicitly, the limit of the connected centres is central
and connected, and contains $C$ by projection. The limit of
the derived groups equals $D$ since the commutators generate
each projected derived group. The same argument applied to
these perfect groups gives topological perfection. The
intersection projects into finite groups separating its points.

We check ergodicity on $C$ and $D$ separately. If a nontrivial
character of $C$ had finite orbit, some positive power would
annihilate $C\cap D$, whose image in the circle is finite.
The power is still nontrivial by connectedness. It would
give a character with finite orbit on $W/D$, impossible by
ergodicity. Thus the action on $C$ is ergodic.

Suppose a nontrivial irreducible representation $\rho$ of $D$
returns to its class after $m>0$ steps. Its dimension $d$ is
at least two by topological perfection. By Schur's lemma the map
\[
              W\longrightarrow\PU(d),\qquad ca\longmapsto
                        [\rho(a)]\quad(c\in C,\ a\in D)
\]
is well-defined, since $C\cap D$ is central. It is a continuous
nonconstant homomorphism. Under $U^m$ it transforms by a fixed
conjugation. Distance to the identity for a bi-invariant metric
on $\PU(d)$ would be a continuous nonconstant invariant function
on $W$, contradicting mixing there and full support of Haar
measure. Hence the action on $D$ is ergodic as well.

Apply Dateyama \cite{Da} to $C$. All Lie group images of $D$
are connected and semisimple by topological perfection, so
Lemma~\ref{lem:word} applies. Multiplication from $C\times D$
onto $W$ is an equivariant surjection. This gives weak
specification on $W$.

\subsection{Passing between components}

We detail the topological step to specify exactly what is
needed of the component quotient. Kitchens and Schmidt
\cite[Proposition~5.9 and Corollary~5.10]{KS} give a product
decomposition up to topological conjugacy and ergodicity on
the identity component. Here is a direct argument using only
finite blocks for the passage between components.

\subsect{Ergodicity on the identity component}
Let $W=K^0$. Suppose a nontrivial irreducible representation
$\rho$ of $W$ returns to its class under $U^m$, $m\ge1$.
Its stabilizer for conjugation by $K$ is open, because
conjugation acts continuously on the character in $L^2(W)$
and distinct irreducible characters are orthogonal. The
stabilizer is $U^m$-invariant and has positive measure, so
it is all of $K$ by mixing.

If $d=\dim\rho>1$, an intertwining unitary implementing
conjugation by $a\in K$ on $\rho$ is unique modulo scalars.
This defines a continuous homomorphism $K\to\PU(d)$, since its
graph is closed by the intertwining equations. It restricts on
$W$ to the projectivization of $\rho$ and is therefore
nonconstant. By uniqueness, applying $U^m$ conjugates its
value by the fixed projective unitary implementing $U^m$ on
$\rho$. Distance to the identity gives the same contradiction
as above.

If $\rho$ is a character of dimension one, it occurs in the
restriction of some irreducible representation of $K$.
Indeed the restrictions of matrix coefficients span a dense
subspace of $C(W)$ by Peter--Weyl and extension of continuous
functions. The subspace of type $\rho$ is invariant under $K$
by the stabilizer assertion, hence is the whole representation.
Its determinant gives a character $\theta$ of $K$ extending
a positive power of $\rho$. The ratio
$(\theta\circ U^m)/\theta$ factors through the profinite group
$K/W$ and has finite order. A positive power of $\theta$ is
therefore $U^m$-invariant, yet remains nontrivial on the
connected group $W$. This contradiction proves ergodicity
on $W$.

\subsect{Correcting a lift}
It suffices to work in each Lie alphabet shift factor of $K$.
Use $K$ for such a factor and again put $W=K^0$. This is a
closed group shift, so we can choose $r$ as in the proof
of Lemma~\ref{lem:word} for $W$, using $r+1$ consecutive
coordinates to test a word. Code each $(r+1)$-block of $K$
by its coset modulo the projected $(r+1)$-blocks of $W$.
The quotient alphabet is finite. Indeed the projection of
$W$ is the identity component of the projected Lie group,
since it is connected and the quotient by it is an image of
the profinite group $K/W$. The code image is an ergodic
finite-alphabet group shift. By the proof of
Lemma~\ref{lem:word} its words admit exact connections of
all sufficiently large lengths.

Choose a product metric on the Lie alphabet shift using a
right-invariant alphabet metric. To shadow the requested
segments to a given accuracy, it suffices to approximate
their words enlarged by a fixed number of sites at each end
to a sufficiently small alphabet tolerance. Enlarge enough
that every word has at least $r+1$ letters. Impose the codes
of all internal $(r+1)$-blocks in each enlarged word, connect
the code words, and lift the resulting code sequence to
$k\in K$. This is possible with a constant gap requirement.
Negative indices in an enlarged first word can be handled
by shifting all intervals and then shifting back, since this
is a bilateral shift.

On an enlarged interval multiply the desired word on the right
by the coordinatewise inverse of the corresponding word of
$k$. Every $(r+1)$-block of this correction belongs to the
language of $W$, hence the whole correction does by the
successor argument of Lemma~\ref{lem:word}. Use weak
specification in $W$ to approximate the correction words by
a single point $w'\in W$ to the required alphabet tolerance.
Right invariance now gives the desired approximation by $w'k$.
For a segment of length $n$ the required original gap is
bounded by a constant plus the gap in $W$ for length $n$
plus a fixed enlargement of its argument, that is, by
$C+M_{\eps'}(n+2a)$ for suitable constants $C,a,\eps'$.
This is $o(n)$. Passing to the inverse limit completes the
topological part of Proposition~\ref{prop:haar}.

\subsection{Why the Pinsker field is trivial}

The stronger Bernoulli property for ergodic automorphisms of
compact metrizable groups is classical. See \cite[p.~2]{Seward}
for the results of Lind and of Miles and Thomas.
We give a direct argument for the property needed here, valid
also at infinite entropy. Work on the invertible
group $(K,U)$ above with Haar probability $m$, and suppose
$f\in L^2(\cP_m)$. Multiplication maps the product system with
measure $m\otimes m$ onto $(K,m,U)$, so $f(xy)$ belongs to the
product system's Pinsker space. For $v\in\mathcal D_m$ and
any simple real $a$ bounded by one, $v(x)a(y)$ satisfies
\eqref{eq:md} for a product partition by independence. Thus
$f(xy)$ is orthogonal to all these products. By
Lemma~\ref{lem:md}, $f(\cdot\,y)$ belongs to $L^2(\cP_m)$ for
almost every $y$, using separability to take a countable dense
family of tests. Continuity of translations in $L^2$ extends
this to every $y$. The same holds for left translations.

By Peter--Weyl, the matrix coefficient spaces for the different
irreducible representations occur with multiplicity one as
irreducible subspaces for the two-sided action of $K\times K$
on $L^2(m)$. If the Pinsker field is nontrivial, its invariant
closed space must therefore contain a whole nontrivial matrix
coefficient space. The bilateral process of that representation
is then a nontrivial compact group factor of entropy zero with
its Haar measure.

Yet every nontrivial group factor obtained by a continuous
surjective homomorphism has positive Haar entropy. It inherits
weak specification. Fix two distinct points and take accuracy
less than a quarter of their distance in a compatible
translation-invariant metric. Specify either point at each of
$k$ single times with fixed spacing larger than
$1+M_\eps(1)$. The resulting $2^k$ orbits are separated by a
fixed distance over $N=O(k)$ times. The corresponding Bowen
balls of a sufficiently small fixed radius are disjoint and
have equal Haar measure by translation invariance and the
homomorphism property. In fact a Bowen ball of this radius
about any point is a translate of the one about the identity.
Each $N$-name of a finite measurable
partition of smaller diameter is contained in such a ball
about one of its own points, hence has measure at most
$2^{-k}$. Its block entropy is at least $k\log 2$.
This contradiction proves Proposition~\ref{prop:haar}.

\section{Lifting along the whole sequence of weights}\label{sec:lift}

We prove Theorem~\ref{th:lift}. Think of the points
$z_i=S^iz$ as fixed. We have to fill in a second row, using
the conditional laws in $\gamma$ and eventually following a
single orbit in $X$. Three lengths are useful. A piece of length
$p$ will follow a true orbit. We sample it inside a window of
length $k$ to control the alignment of the two rows. We make
the choices on an interval of length $H$ to control the
fluctuations of the sampling. We will take $p\ll k\ll H$ and
let all three lengths grow.

Two obstacles arise for general weights. The starting positions
of disjoint pieces could see a different law from the one at
all positions. Also, a single weight may put substantial mass on
regions built at many different scales. We treat alignment by
a finite averaging calculation and the change of scale by a
conditional maximal estimate.

\subsection{Sampling inside windows}

Use real continuous tests $F$ on $Z\times X$ bounded by one.
For a finite Borel partition $\cA$ of $Z$ define
\begin{equation}\label{eq:h}
 h_{k,\cA}^F(z')=
 \E_\gamma\left(
    \frac1k\sum_{t=0}^{k-1} F(S^t Z',R^t X')
                 \,\middle|\, Z'\in\cA(z')\right),
\end{equation}
where $(Z',X')$ has law $\gamma$, and $\cA(z')$ denotes its
atom at $z'$. Set the value to zero on null atoms. Invariance
gives $\int h_{k,\cA}^F\dd\nu=\int F\dd\gamma$.

\begin{lem}\label{lem:sample}
Let $p\mid H$, $2p\le k\le H$, and let $I$ be an interval of
$H$ consecutive indices. Fix $s$ tests. Suppose, for each test
$F$, that $F(S^tz',x')$ varies by at most $\omega_F$ for
$z'$ in any one atom, for fixed $x'$ and $0\le t<k$.
Divide $I$ into pieces of length $p$. There are points $x_i$,
$i\in I$, following an orbit of $R$ on each piece, with
\begin{align}
 \abs{\frac1H\sum_{i\in I}\big(F(z_i,x_i)-h_{k,\cA}^F(z_i)\big)}
  &\le \omega_F +\sqrt{sp/H}
           +C\left(\frac pk+\frac kH+\frac{N_I}H\right),
                \label{eq:sample}
\end{align}
simultaneously for all $s$ tests. Here $C$ is absolute and
$N_I$ counts the $i\in I$ with $\nu(\cA(z_i))=0$.
\end{lem}

\begin{proof}
For each piece $[a,a+p)$ independently choose $u$ uniformly
in $\{0,\ldots,k-p\}$ and put $b=a-u$. If $[b,b+k)\subset I$
and $\cA(z_b)$ has positive mass, draw $(Z',X')$ from
$\gamma$ given $Z'\in\cA(z_b)$ and put
\[
                       x_{a+r}=R^{u+r}X'\qquad(0\le r<p).
\]
In other cases use any orbit piece. No value of $z_b$ is
needed outside $I$.

Compute the expectation of the first average by grouping
terms according to the window start $b$. A complete window
of positive mass receives exactly the pieces contained in it,
once each with coefficient $1/(H(k-p+1))$ per site. On those
sites, replacing the first coordinate $z_{b+t}$ by $S^tZ'$
costs at most $\omega_F$ after averaging. The omitted ends have
total length less than $2p$. Completing the sum and replacing
$k-p+1$ by $k$ costs $O(p/k)$ over all windows. The incomplete
windows arise only for pieces within $O(k)$ of the boundary,
and there are at most $k$ missing interior start positions at
the right end of $I$. The cost is $O(k/H)$. The total coefficient
from one null start is at most $k/(H(k-p+1))$, accounting for
the last term of \eqref{eq:sample}.

The variance of each average is at most
$(H/p)(p/H)^2=p/H$ by independence between pieces. The
expectation of the sum of the $s$ squared deviations is at
most $sp/H$. Some realization therefore works for all tests.
\end{proof}

\subsection{Comparing different scales}

For $j\ge2$ put
\[
                 p_j=j,\qquad k_j=j^2,\qquad H_j=j^4.
\]
Choose increasing finite partitions $\cA_j$ of $Z$ with
$\nu$-null boundaries such that points in the same atom stay
within $1/j$ under $S^t$ for $0\le t<k_j$. Refine inductively
using inverse images of finite partitions into continuity sets
of small diameter. The boundaries remain null by continuity
and invariance. Write $h_j^F=h_{k_j,\cA_j}^F$.

\begin{lem}\label{lem:envelope}
For each test $F$,
\[
               \lim_{r\to\infty}\int
                  \sup_{j\ge r}|h_j^F-h_r^F|\dd\nu=0 .
\]
\end{lem}

\begin{proof}
Let $A_jF$ be the average inside \eqref{eq:h} at length $k_j$.
By Birkhoff's theorem $A_jF$ tends $\gamma$-almost surely to
a bounded $F^*$. This function can depend on both coordinates.
For $j\ge r$, with $\cA_j$ pulled back from $Z$,
\[
 |h_j^F-\E_\gamma(F^*\mid\cA_j)|
 \le \E_\gamma\big(\sup_{l\ge r}|A_lF-F^*|\mid\cA_j\big)
       \quad\text{almost surely}.
\]
For fixed $r$ the right side converges almost surely as $j$
increases to the conditional expectation given the first
coordinate, by martingale convergence. These limiting majorants
decrease to zero as $r\to\infty$. Since the middle conditional
expectations of $F^*$ converge as well, $h_j^F$ converges
$\nu$-almost surely. Bounded convergence proves the lemma.
\end{proof}

We now choose where to use each scale. By truncation and
renormalization we may suppose every weight in every sequence
has finite support. The $\ell^1$ errors may be chosen to tend
to zero and \eqref{eq:reiter} is preserved. Enumerate the
additional sequences, if any. Choose strictly increasing
integer thresholds $n_J$ such that, for $m\ge n_J$,
\begin{equation}\label{eq:threshold}
 H_J\delta(w_m)\le 1/J,\qquad
 \sum_{A\in\cA_J}\abs{\sum_{i:z_i\in A}w_m(i)-\nu(A)}
                  \le1/J .
\end{equation}
The second inequality uses genericity and the boundary
condition. Require the first also for the first $J$ additional
sequences. Tile $\N_0$ by consecutive finite stages $[B_j,B_{j+1})$
beginning at $B_2=0$, each of positive length divisible by $H_j$.
Choose $B_{j+1}$ beyond all supports with $m<n_{j+1}$ for
the principal and first $j$ additional sequences. Use intervals
of length $H_j$ and pieces of length $p_j$ in stage $j$.
Denote the stage of $i$ by $j(i)$.

For $n_J\le m<n_{J+1}$ all sites of positive weight have
$j(i)\le J$. Replacing $w_m$ by its average on each interval
changes it by at most $H_J\delta(w_m)$ in $\ell^1$. Indeed,
on an interval the sum of deviations from its mean is at most
its length times the sum of internal absolute increments.
The same bound holds for averaging on pieces. It applies to
each extra sequence once $J$ includes it. Also, fixed finite
sets have vanishing mass since $\max_i w_m(i)\le\delta(w_m)$.

For the main sequence these choices imply
\begin{equation}\label{eq:variable}
                  \sum_i w_m(i) h_{j(i)}^F(z_i)
                             \ra \int F\dd\gamma.
\end{equation}
To see this, fix $r$. The stages below $r$ have vanishing
mass. For the other stages bound the cost of replacing
$h_{j(i)}^F$ by $h_r^F$ by the weighted average of
$\max_{r\le j\le J}|h_j^F-h_r^F|$. This envelope is constant
on the atoms of $\cA_J$. By \eqref{eq:threshold} the average
is at most its $\nu$-integral plus $2/J$. For fixed $r$ the
weighted average of $h_r^F$ tends to its integral. Let $m$ and
then $r$ tend to infinity and use Lemma~\ref{lem:envelope}.
Likewise the weight of sites whose current atom is null is
at most $1/J$, since each such site lies in a null atom of
the refining partition $\cA_J$. There is no assumption that
the point $z$ avoids null sets.

\subsection{Constructing the second row}

Take a countable dense sequence in the unit ball of the real
continuous functions on $Z\times X$. On every interval at
stage $j$ apply Lemma~\ref{lem:sample} to the first $j$ tests.
The resulting sequence $(x_i)$ follows one orbit on each piece.
For a fixed test in the list its oscillation term tends to
zero by uniform continuity. The terms $p_j/k_j$, $k_j/H_j$
and $\sqrt{jp_j/H_j}$ tend to zero. Flatten the weights on
intervals before applying \eqref{eq:sample}, and restore them
afterwards, at total cost $o(1)$. The estimate for null atoms
above controls the weighted contribution of $N_I/H_j$.
Thus \eqref{eq:variable} and density give
\begin{equation}\label{eq:row}
                    \sum_i w_m(i)\delta_{(z_i,x_i)}
                                  \ra\gamma .
\end{equation}
Neither this construction nor the choice of stage endpoints
requires ergodicity. In fact the cuts can be fixed before the
joining is given.

\subsection{Additional marginal requirements}

If extra sequences are prescribed, suppose $\mu$ ergodic.
For a piece $P$ let $\eta_P$ be the empirical probability
of its $x_i$, and write $P(i)$ for the piece containing $i$.
On the compact space of probabilities on $X$ consider
\[
               \Lambda_m=\sum_i w_m(i)\delta_{\eta_{P(i)}} .
\]
Its barycentre tends to $\mu$ by \eqref{eq:row} and flattening
on pieces. Any limit of $\Lambda_m$ is supported on invariant
measures since the lengths tend to infinity off finite sets
and each piece follows a true orbit. For instance the invariance
error on a continuous test of norm one is at most $2/|P|$.
Ergodicity makes $\mu$ extreme among invariant probabilities,
so $\Lambda_m\to\delta_\mu$.

Use a metric $d_*$ for weak convergence. There exist tolerances
$\tau_P\to0$ as the starting site of $P$ tends to infinity
such that pieces with $d_*(\eta_P,\mu)>\tau_P$ have total
$w_m$-mass tending to zero. In detail, choose increasing
indices $m_r$ after which the mass with distance $>1/r$ is
at most $1/r$. Choose increasing sites $C_r$ beyond all
supports with $m<m_r$. Give pieces starting in $[C_r,C_{r+1})$
tolerance $1/r$, and use a sufficiently large tolerance before
$C_1$. For $m_r\le m<m_{r+1}$ every piece meeting the support
has tolerance at least $1/r$. This proves the claim.

Replace each offending piece by the beginning of equal length
of an ordinary generic orbit for $\mu$, available by ergodicity.
Equation~\eqref{eq:row} persists. Now $\eta_P\to\mu$ along
\emph{all} pieces. Flattening on pieces shows that the modified
row has marginal limit $\mu$ along every extra sequence.

\subsection{Shadowing}

We use Downarowicz's lemma \cite[Lemma~2.4]{D}. For a
concatenation of orbit segments of lengths tending to infinity
in a system with weak specification, there is a point $x$ whose
orbit shadows the concatenation with errors tending to zero
on a suffix of each segment of relative length tending to one.
In particular,
\[
               \frac1{|P|}\sum_{i\in P} d(R^ix,x_i)\ra0
\]
along the pieces. Since the weights can be flattened on these
pieces at cost $o(1)$, replacement by $R^ix$ preserves
\eqref{eq:row} and all extra marginal limits. This completes
the proof of Theorem~\ref{th:lift}.

\subsection{Several prescribed limits above one point}

There is a case where every index can be retained for several
prescriptions at once. For clarity, take a list indexed by
positive integers, repeating entries in the finite case.

\begin{cor}\label{cor:many}
Suppose $z$ is $w^l$-generic for $\nu_l$ for each $l\ge1$.
Let $\gamma_l$ be invariant probabilities on $Z\times X$ with
first marginals $\nu_l$. Assume that for a single Borel
probability kernel $K$ one has
\[
                     \gamma_l(dz',dx')=\nu_l(dz')K(z',dx')
                     \qquad(l\ge1).
\]
There exists $x\in X$ with $e_m^{w^l}(z,x)\to\gamma_l$
for every $l$. If the second marginals are all the same
ergodic $\mu$, one may also impose the additional marginal
requirements of Theorem~\ref{th:lift}.
\end{cor}

In particular one may prescribe the joinings freely if the
$\nu_l$ are mutually singular, for instance when they are
distinct ergodic laws. In that case combine the separate
conditional laws on disjoint Borel sets of full measure for
their respective first marginals. In general some restriction
is needed, as one sees by repeating a sequence of weights.

\begin{proof}
Use $\nu=\sum_l2^{-l}\nu_l$, $\gamma=\sum_l2^{-l}\gamma_l$
in the construction, including the choice of the partitions.
Write $g_l=d\nu_l/d\nu$. The hypothesis gives
$d\gamma_l/d\gamma=g_l\circ\pi_Z$, where $\pi_Z$ is projection.
By the proof of Lemma~\ref{lem:envelope},
$h_j^F\to h^F=\E_\gamma(F^*\mid Z)$ almost surely for $\nu$
and hence for each $\nu_l$. Thus
\[
             \int h^F\dd\nu_l
                =\int F^*(g_l\circ\pi_Z)\dd\gamma
                =\int F^*\dd\gamma_l
                =\int F\dd\gamma_l .
\]
The last equality follows by invariance since the bounded
averages defining $F^*$ converge also $\gamma_l$-almost surely.

Impose \eqref{eq:threshold} for the first $J$ sequences, each
with its own $\nu_l$, and choose the stage ends beyond all
corresponding earlier supports as before. Each fixed $l$ now
has the same envelope estimate with integral taken against
$\nu_l$. In replacing $h_j^F$ by $h_r^F$, its limiting average
at fixed $r$ is $\int h_r^F\dd\nu_l$, tending to
$\int F\dd\gamma_l$ as $r\to\infty$. Atoms null for $\nu$ are
null for all $\nu_l$. The choices on each interval in
Lemma~\ref{lem:sample} use only $\gamma$ and do not depend on
the weights later used to sum the estimates. This proves
\eqref{eq:row} for each prescription.

In the case with extra requirements, include in the flattening
and support conditions, after truncation, the weights
\[
                q_m=\frac{\sum_{l\le m}2^{-l}w_m^l}{1-2^{-m}} .
\]
They form a Reiter sequence by dominated convergence, and
the second marginal for these weights tends to $\mu$ by the
same argument. Apply the replacement of atypical pieces with
respect to $q_m$. Its cost tends to zero also for each fixed
$w^l$ since $w_m^l\le 2^l q_m$ for $m\ge l$. In either case
finish by shadowing.
\end{proof}

\section{One point realizing all joint limits}\label{sec:sim}

We prove Theorem~\ref{th:sim}. We still have weak specification
in $(X,R)$ and now assume that $\mu$ is ergodic. Given
$((Z_l,S_l),z_l,w^l)$ as in that theorem, let
\[
                  K_l=\bigcup_{\nu\in V_{w^l}(z_l)} J(\nu,\mu).
\]
It is a compact set in the space of probabilities on $Z_l\times X$.
Indeed invariance is closed, both marginal maps are continuous,
and $V_{w^l}(z_l)$ is compact. Choose a countable dense subset
of each $K_l$, and list the chosen measures with their indices
$l$ so that every chosen pair recurs infinitely often. At stage
$j$ write $l=l(j)$ for its index, $\gamma_j$ for the target
and $\nu_j$ for the first marginal. We require no convergence
of the targets.

\subsection{One stage, one target}

As in Section~\ref{sec:lift}, truncate the weights, use
$p_j=j$, $k_j=j^2$, $H_j=j^4$ from stage $2$ on, and choose
thresholds $n_J$ with $H_J\delta(w_m^l)\le1/J$ for
$l\le J$ and $m\ge n_J$. On each $Z_l\times X$ and also on
$X$ fix dense lists in the unit balls of the real continuous
functions.

Suppose the row $(x_i)$ has been fixed up to but not including
$B_j$, with $B_2=0$. Take the first $j$ tests for the current
product and the first $j$ for $X$ alone. Choose a finite
$\nu_j$-continuity partition $\cA$ of $Z_l$ fine enough for
the oscillations of Lemma~\ref{lem:sample} to be at most
$1/j$ with $k=k_j$. Put $z_{l,i}=S_l^iz_l$. Since $\nu_j$
is a limit for $z_l$, there is an index $m(j)$ larger than
all previous choices for which $q=w^l_{m(j)}$ satisfies
\[
 q([0,B_j))\le1/j,\quad H_j\delta(q)\le1/j,\quad
 \sum_{A\in\cA}
       \abs{\sum_{i:z_{l,i}\in A} q(i)-\nu_j(A)}\le1/j.
\]
The first two follow from asymptotic invariance along the
subsequence giving the third. Choose $B_{j+1}$ beyond the
support of $q$ and beyond the supports of all weights of the
first $j$ sequences with index less than $n_{j+1}$, with the
new stage length a positive multiple of $H_j$.

Apply Lemma~\ref{lem:sample} on the new intervals with this
one partition and target. For the chosen tests $F$ we have
\begin{equation}\label{eq:onestage}
    \abs{\sum_i q(i)F(z_{l,i},x_i)-\int F\dd\gamma_j}=O(1/j)
\end{equation}
with an absolute constant. Indeed the average of
$h_{k_j,\cA}^F$ has the indicated integral up to $1/j$ by
the partition estimate. The earlier stages and null atoms
each have mass at most $1/j$. Flattening the weights on the
new intervals costs at most $1/j$, and the fluctuation term
is bounded by $\sqrt{2jp_j/H_j}$. This time no comparison
of conditional expectations at different scales is needed.

\subsection{Keeping the same marginal throughout}

In stage $j$, distribute the mass of $q$, restricted and
renormalized to the stage, over the empirical probabilities
$\eta_P$ of the new pieces as in Section~\ref{sec:lift}.
The barycentres tend to $\mu$ as $j\to\infty$ by
\eqref{eq:onestage} and flattening on the new pieces. This is
why we included a common list of tests on $X$. All pieces
have length $p_j\to\infty$, so the laws on empirical
probabilities converge to $\delta_\mu$ by extremality.
Choose tolerances tending to zero slowly enough that the
mass of pieces failing the tolerance tends to zero. Replace
all such pieces by beginnings of an ordinary generic orbit.
We obtain a row with $\eta_P\to\mu$ along every piece.
The error in \eqref{eq:onestage} still tends to zero for
the chosen tests, since the old prefix has mass at most
$1/j$ and no later stage meets the support.

Apply the shadowing argument at the end of Section~\ref{sec:lift}.
For each fixed $l$ the weights can be flattened on pieces
at cost tending to zero, by the thresholds and the supports
used to choose the stage ends. This proves that the resulting
point $x$ is generic for $\mu$ along all the sequences. For
each fixed chosen target, take the subsequence of its visits.
Equation~\eqref{eq:onestage}, the replacements and shadowing
give that target as a joint limit along this subsequence.
Compactness now gives $K_l\subset V_{w^l}(z_l,x)$. The
reverse inclusion follows by projection and asymptotic
invariance. This proves \eqref{eq:sim}.

In particular, for any fixed $z$ and $w$ in
Theorem~\ref{th:common}, the same $x$ gives the entire set of
possible limiting distributions for every continuous
translation rule $A$. It consists of the images under
$(z',x')\mapsto A(z')(x')$ of the joinings on the right of
\eqref{eq:sim}. The order of choice is important. The input
orbit is fixed before $x$, whereas the test of that orbit
can be chosen afterwards.

\section{The range of agreement at fixed entropy}\label{sec:agreement}

We return to the example in the first paragraph. The test will
be the frequency of the identity in the translated orbit. To
state the result, let $B$ be any finite group of order $q\ge2$,
let $m_q$ be the uniform product law on $B^{\N_0}$, and let
$\nu$ be a stationary law on this shift. Put
\[
                M(\nu)=\max_{\theta\in J(m_q,\nu)}
                          \theta\{X_0=Y_0\}.
\]
The maximum exists by compactness. It is $1-\bar d(m_q,\nu)$
in Ornstein's distance, with Hamming cost. See
\cite{Ornstein,GNS} for the distance and its extensions.

There are two ways to read the same maximum. Fix a $w$-generic
point $y$ for $\nu$. Then $M(\nu)$ is the greatest limiting
frequency of the identity in $xy^{-1}$ over $x$ normal for
$m_q$. One can instead fix a normal $x$ and optimize over
$y$ generic for $\nu$. In either statement we take the
frequency using $w$, and admit only pairs for which it exists.
Using a limit superior gives the same answer. Indeed any such
upper limit is given by a joining after extraction, and either
marginal point can be fixed in advance when applying
Theorem~\ref{th:lift} to full shifts. A full shift has weak
specification by direct concatenation.

Let $b(s)=-s\log s-(1-s)\log(1-s)$, with the continuous
endpoint values. Define
\begin{align*}
 F_q(e)&=b(e)+e\log(q-1) \qquad(0\le e\le1-1/q),\\
 U_q(h)&=1-F_q^{-1}(\log q-h).
\end{align*}
For a distribution $p$ on $B$ let $\HH(p)$ denote its Shannon
entropy and put $a(p)=\sum_{i\in B}\min(p_i,1/q)$. Define
$L_q(h)$ by
\begin{equation}\label{eq:lowercurve}
 L_q(h)=\min\{v:(h,v)\in\operatorname{conv}
                 \{(\HH(p),a(p)):p\text{ a distribution on }B\}\}.
\end{equation}
The convex hull is compact. For $q=2$ we have
$a(p)=1/2+\min(p_1,p_2)$, so
$L_2(h)=1/2+b^{-1}(h)$ by convexity of the inverse on
$[0,1/2]$.

\begin{thm}\label{th:range}
For $0<h<\log q$ the set of values of $M(\nu)$ at entropy
rate $h$ is exactly
\begin{equation}\label{eq:range}
                         [L_q(h),U_q(h)).
\end{equation}
The same set is obtained with $\nu$ ergodic. At $h=0$ and
$h=\log q$ the only values are $1/q$ and $1$, respectively.
\end{thm}

The lower endpoint uses a sequential coupling, as in the
transport bounds of Marton \cite{Marton,Marton96}.
The convex set in \eqref{eq:lowercurve} is the conditional
entropy versus variation region of Rioul \cite[Theorem~7]{Rioul},
with agreement equal to one minus total variation from the
uniform law. The upper endpoint is the classical rate--distortion
curve for a uniform source with Hamming distortion
\cite{Shannon}. For stationary coding see \cite{GNO,GNOrate}
and for entropy continuity see \cite{PW}. In particular,
Mao, Gray and Linder \cite[eq.~(7)]{MGL} give the infimum of
the process distance over stationary ergodic laws with an
entropy-rate bound as the operational distortion--rate function.
Under their hypotheses they also study reproduction laws at
each fixed block length and discuss nonattainment for Gaussian
coding \cite[Corollary~2 and the following discussion]{MGL}.
What needs
to be shown here is which values occur for stationary
\emph{laws}, with an exact entropy rate, including ergodicity
and the status of the endpoints.

\subsection{Attaining the lower endpoint}

Use bilateral processes, which give the same joining problem
by natural extension. Let $p_i$ be the conditional law of $Y_i$
given its strict future, using translates of one conditional
kernel. For each $p$ couple $p$ to the uniform law with
agreement $a(p)$, the maximum possible by inspection of each
diagonal entry. This can be done measurably by placing those
diagonal masses first and then using the normalized product
of the remaining masses when they are nonzero.

Given the entire $Y$, draw the $X_i$ independently using the
conditional laws given $Y_i$ in these couplings for $p_i$.
Then $X_i$ is uniform given the strict future of $Y$. All
$X_j$ with $j>i$ are obtained from that future and independent
extra randomness. Thus $X_i$ is independent of the strict
future of $X$ as well. This gives a stationary joining with the
uniform product law. Since $\E\HH(p_0)=h(\nu)$,
\[
                 M(\nu)\ge\E a(p_0)\ge L_q(h(\nu)).
\]

Represent the minimizing point in \eqref{eq:lowercurve} by a
finite combination of distributions $p^j$ with weights $t_j$.
Divide the circle into intervals of lengths $t_j$ and code an
irrational rotation with a uniform initial phase by these
intervals. Given the code, draw letters $Y_i$ independently
using $p^j$ at times of type $j$. This is an ergodic process,
being a factor of the product of the rotation with a mixing
independent process. The type block on $n$ sites has entropy
$O(\log n)$ since it is determined by a partition of the
circle into $O(n)$ intervals. Conditioning on it gives entropy
$n\sum_j t_j\HH(p^j)$ for the letters, so $h(\nu)=h$.

Lift any joining of $X,Y$ to include the phase by taking its
conditional law given the bilateral $Y$, independently of $X$
given $Y$. This is invariant by equivariance of disintegration.
The independent uniform process is independent of the
rotation in this joining. Indeed apply the conditional entropy
calculation of Lemma~\ref{lem:md} to its letter partition
and any finite partition of the rotation. The present letter
is still uniform given all future letters and that partition.
Iterating from the start of a finite block gives independence
of the entire block and the rotation. Given a type $j$ the
marginals at zero are therefore uniform and $p^j$. The
agreement is bounded by $a(p^j)$. Integration proves exact
attainment at the lower endpoint.

\subsection{Why the upper endpoint is missing}

In an optimal joining set $E_i=X_iY_i^{-1}$ and $e=1-M(\nu)$.
Then $e\le1-1/q$ by the independent joining. Using $Y,E$
to reconstruct $X$ gives
\begin{equation}\label{eq:fano}
        \log q\le h(Y,E)\le h(Y)+h(E)
             \le h+\HH(E_0)\le h+F_q(e).
\end{equation}
The last inequality maximizes entropy at fixed error mass.
Equality there requires equal masses on all nonidentity letters.
It follows that $M(\nu)\le U_q(h)$.

If equality holds, $E$ is independent and identically distributed
and is independent of $Y$ as a process. Indeed the conditional
block entropies $\HH(E_{[0,n)}\mid Y_{[0,n)})$ are subadditive.
Their rate is $h(Y,E)-h(Y)=\HH(E_0)$, and each is at most
$n\HH(E_0)$. Hence each equals that upper bound, giving both
independences. The one-letter channel from $Y$ to $X$ is
\[
                c I+(1-c)P,\qquad c=1-\frac{qe}{q-1},
\]
where $P$ replaces a distribution by the uniform one.
For $0<h<\log q$ equality forces $e<1-1/q$, hence $c>0$.
The channel and every tensor power are invertible. Since every
block of $X$ has the uniform product law, the same would
hold for $Y$, a contradiction. At entropy zero
\eqref{eq:fano} forces $M=1/q$, and at entropy $\log q$ the
only law is the uniform product law.

\subsection{Approaching the upper endpoint with mixing laws}

Fix $0<h<\log q$. Take $0<r<h$ and choose $d<1-1/q$ with
$\log q-F_q(d)<r$. For block length $H$ choose
$\lfloor\exp(rH)\rfloor$ independent uniform words. The uniform
mass of a Hamming ball of radius $\lfloor dH\rfloor$ is
$\exp(H(F_q(d)-\log q+o(1)))$ by the binomial formula and
Stirling's estimate. Thus the mean probability that no word
lies within this radius of a uniform input tends to zero.
Some deterministic code has mean distortion per letter at
most $d+o(1)$ by choosing a closest word with fixed tie breaking.

To use this code in a mixing process, place independent marks
of probability $\delta$ on the integers, independently of the
uniform source $X$. On each interval from a mark up to the
next mark, use the code on consecutive full $H$-blocks
starting at the first mark. Fill the remainder by a fixed
letter. The resulting $Y$ is a factor of an independent
process. The probability of lying in a remainder is at most
$\delta H$, since the next mark must be within $H$ sites.
Full blocks see a uniform input because their locations are
independent of $X$. Consequently
\begin{equation}\label{eq:markentropy}
          \Prb(X_0\ne Y_0)\le d+o(1)+\delta H,
          \qquad h(Y)\le r+b(\delta).
\end{equation}
For the entropy estimate, describe a length-$n$ segment by
its marks, the initial offset modulo $H$ since the preceding
mark, the indices of all complete code words in the segment
and at most $2H$ boundary letters. Given the offset and the
marks, all interior block locations are determined, with
possible ambiguity only within $H$ sites of an end. The fixed
boundary cost disappears as $n\to\infty$.

Let $r\uparrow h$ and $d\downarrow F_q^{-1}(\log q-h)$,
choosing $H$ sufficiently large and then $\delta$ so small
that $\delta H\to0$ and $r+b(\delta)<h$. By
\eqref{eq:fano} and \eqref{eq:markentropy}, along these
choices $h(Y)\to h$ and the agreement tends to $U_q(h)$.
To reach entropy $h$ exactly, replace each $Y_i$ independently
with probability $s$ by a fresh uniform letter. The resulting
mixing process $Y^{(s)}$ has entropy continuous in $s$. Indeed
couple the replacement decisions using the same thresholds and
fresh letters. For nearby $s,s'$ the disagreement probability
is at most $|s-s'|$, giving an entropy-rate difference at most
$F_q(|s-s'|)$ by the error bound in \eqref{eq:fano} applied in
both directions. Also
\[
             h(Y^{(s)})\ge (1-s)h(Y)+s\log q .
\]
Condition on the replacement locations in a block. Each
retained letter contributes at least $h(Y)$ in the chain
rule since its entire past is at least as informative as the
retained past. The fresh letters are independent. Thus some
$s\le (h-h(Y))/(\log q-h(Y))$ gives the desired rate, and
$s\to0$. This changes the agreement by at most $s$.

\subsection{Interpolating without losing ergodicity}

A convex mixture of stationary laws would leave a question
about ergodicity. Instead we use a zero entropy sequence to
decide which of two sources supplies the next letter. A source
advances only when read. The important part is an upper bound
for \emph{every} joining of the resulting process with the
uniform source.

\begin{lem}\label{lem:interleave}
Let $\nu_0$ be ergodic and $\nu_1$ mixing, on $q$ letters.
For $0<t<1$ there exists an ergodic law $\nu_t$ with
\begin{align*}
 h(\nu_t)&=(1-t)h(\nu_0)+t h(\nu_1),\\
 M(\nu_t)&=(1-t)M(\nu_0)+t M(\nu_1).
\end{align*}
\end{lem}

\begin{proof}
Use bilateral versions with independent source paths $Y^0,Y^1$.
Choose an irrational circle rotation $\omega\mapsto\omega+\beta$
whose product with the shift of $\nu_0$ is ergodic. Such
$\beta$ exist since the point spectrum of this ergodic system
is countable. Avoid the angles for which $e^{2\pi i k\beta}$
is an eigenvalue for any nonzero integer $k$, and expand an
invariant function in Fourier series in $\omega$.

Build a tower over this rotation with positive integer height
$r(\omega)$ of mean $1/(1-t)$, taking the two adjacent integer
values bracketing this mean on two intervals. For integer mean
use constant height. With normalized Lebesgue measure times
counting measure on the levels $0,\ldots,r(\omega)-1$, move
up one level or from the top to level zero over
$\omega+\beta$. Give the base type zero and all other levels
type one. The type sequence has frequencies $1-t,t$ and
entropy zero. Indeed an $n$-word is determined by the initial
level and at most $n+1$ successive rotation labels, giving
$O(n)$ possibilities.

Take this tower independently of both sources. At a site of
type $j$ output $Y^j_0$, shift that source by one and leave
the other fixed, while advancing the tower. This preserves the
product law. At returns to the base the map is
\[
   (\omega,Y^0,Y^1)\longmapsto
        (\omega+\beta,\ \sigma Y^0,\ \sigma^{r(\omega)-1}Y^1),
\]
where $\sigma$ is the shift. After $n$ returns the total shift
of $Y^1$ tends to infinity almost surely by the ergodic theorem
and $\int(r-1)>0$. For product tests with a centred factor in
$Y^1$, correlations with any product test therefore tend to
zero by mixing of $\nu_1$ and dominated convergence, integrating
in $Y^1$ first. The remaining factor, the rotation times
$\nu_0$, is ergodic by choice of $\beta$. Taking Ces\`aro means
of correlations and using density proves ergodicity at returns,
hence ergodicity of the entire tower with its sources.

Given the type block of length $n$, with counts $n_0,n_1$,
the output block is an interleaving of two independent initial
blocks of these lengths. Its conditional entropy is the sum of
their block entropies averaged over the type block. Since the
type has entropy zero, $n_j/n$ tend to the indicated frequencies,
and the per-letter entropies are bounded, division by $n$ proves
the first formula.

For the lower bound in the second formula interleave two
independent optimal joinings using the same types. Conditional
on the types the interleaved uniform letters are independent
and uniform. The agreement is the stated weighted mean.
Conversely, lift any joining of the output and a uniform
independent process to the tower and sources by disintegration
over the output path. The uniform process is independent of
the entire type sequence, by the zero entropy of the latter.
Induce the joining on sites of type $j$, that is, restrict and
normalize there and pass to the first return map. The uniform
letters at those successive sites still have the uniform
product law, since their indices are fixed given the type
sequence. The $j$th source has its original law at the
conditioning site by the tower marginal, and advances exactly
once between returns to that type. Hence the two selected
sequences form a stationary joining. Their agreement is at
most $M(\nu_j)$. Averaging over the two types proves the upper
bound.
\end{proof}

Apply Lemma~\ref{lem:interleave} to the minimizing ergodic law
and a mixing law of the same entropy whose agreement exceeds
the desired interior value. This proves Theorem~\ref{th:range}.

\subsection{Agreement with a specified arithmetic sequence}

Let $\lambda_{\mathrm L}(n)=(-1)^{\Omega(n)}$ be the Liouville
function. Consider either of the sequences, indexed from $n=1$,
\begin{equation}\label{eq:arithmetic}
       \lambda_{\mathrm L}(n),\qquad
       \lambda_{\mathrm L}(n)\lambda_{\mathrm L}(n+1)
       \lambda_{\mathrm L}(3n+1)\lambda_{\mathrm L}(3n+2).
\end{equation}
We index these as shift points by placing the first term at
site zero. Use ordinary averages or fix any sequence of
normalized logarithmic averages on $U_m<n\le V_m$ with
$1\le U_m$ and $V_m/U_m\to\infty$.

\begin{cor}\label{cor:liouville}
Fix either sequence in \eqref{eq:arithmetic}. For a stationary
law $\nu$ of signs let $P(\nu)$ be the largest limiting
frequency of agreement with this sequence among all sign
sequences generic for $\nu$, using the chosen averages for
both requirements. As $\nu$ runs over ergodic laws of entropy
$0<h<\log2$ fixed, the values of $P(\nu)$ fill exactly
\[
      \left[\,\tfrac12+b^{-1}(h),\
                       1-b^{-1}(\log2-h)\,\right).
\]
The same holds for all stationary laws of that entropy.
For each fixed law, a single maximizing sequence works
simultaneously for ordinary averages and every sequence
of logarithmic windows as above.
\end{cor}

\begin{proof}
We use Vojdanovski's ordinary affine Chowla theorem
\cite[Theorem~1]{V}, with its arithmetic input
\cite[Corollary~1.2]{OAI}. See also \cite[Section~9]{Pouly}.
For the second sequence in \eqref{eq:arithmetic}, complete
multiplicativity makes the displayed value equal to the
product of the four signs at $3n,3n+1,3n+2,3n+3$. In a
product over distinct shifts cancel all repetitions in pairs.
The least argument occurs once and so the remaining product
is nonempty, with distinct affine roots. All nonempty shift
products therefore have mean zero for ordinary averages for
both sequences. Expanding the indicator of a given word
gives the uniform product law.

These word frequencies persist on the logarithmic windows.
For a centred indicator with partial sums $S(N)=o(N)$, write
$A(N)=S(N)/N$, $A(0)=0$. Its sum with weights $1/n$ on
$u<n\le v$, with $u=\lfloor U_m\rfloor$, $v=\lfloor V_m\rfloor$,
equals
\[
                A(v)-A(u)+\sum_{u<n\le v}\frac{A(n-1)}n .
\]
The boundary is bounded and the last sum is little-oh of the
diverging harmonic mass by splitting at a fixed threshold.
Thus both sequences are normal for the chosen weights.
As at the start of this section, any upper limit of agreement
with a sequence generic for $\nu$ under the chosen weights
is at most $M(\nu)$. Use Theorem~\ref{th:lift} for ordinary
averages and an optimal joining. The same summation formula
applied to each centred indicator of a \emph{joint} word
gives the very same joining on every such sequence of
logarithmic windows. Thus $P(\nu)=M(\nu)$ simultaneously.
Apply Theorem~\ref{th:range}.
\end{proof}

For instance, at $h=(\log 2)/2$, put $p=b^{-1}(h)$.
The range runs from $1/2+p$ (included) to $1-p$ (excluded),
about $61.003\%$ to $88.997\%$. The independent biased law in
the introduction attains the lower end. The sequence being
predicted is prescribed and all word frequencies of the
predicting sequence are constrained. There is no causality
or computability requirement on the prediction.

\par
\subsect{Arithmetic input and assistance}
Only Corollary~\ref{cor:liouville} uses arithmetic cancellation.
In addition to the route through \cite{OAI}, we checked the
affine Liouville input in Lean 4.35.0, using Vojdanovski's work
with Codex \cite{V} and the compact GRH formalization from
Alp\"oge's work with Claude \cite{Alpoge}. Details of the
interface are given in \cite[Section~9 and closing note]{Pouly}.
This check concerns the arithmetic input alone.
OpenAI Codex (GPT-6) provided substantial assistance with the
research, proofs, literature searches, writing, internal review
and preparation of the files. No part is claimed to have been
verified and understood by a human. The dynamical and coding arguments
here have not been formally verified.

\end{document}